\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage{amssymb,booktabs}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.85in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Solvability and prefix sums on finite groups},
 pdfauthor={Kevin Cui},pdfsubject={Finite groups, invariant rings and multilinear algebra}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Sym}{\mathrm S}
\newcommand{\Alt}{\mathrm A}
\newcommand{\oo}{\mathbf{1}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}
\newcommand{\eqn}[1]{\eqref{eq:#1}}
\newcommand{\Lean}[1]{\texttt{\small #1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\textup{doi:#1}}}
\title[Solvability and prefix sums]{Solvability and prefix sums on finite groups}
\author[Kevin Cui]{Kevin Cui}
\date{December 29, 2026}
\thanks{Kevin Cui, ORCID \href{https://orcid.org/0009-0000-7935-6525}{0009-0000-7935-6525}.
A verification statement and an AI use declaration appear at the end.}
\begin{document}
\begin{abstract}
For a finite group $G$ and $n\ge1$, consider functions on $G^{n-1}$.
For each nonidentity element, sum the function over the $n$ ways
of multiplying a prefix on the right by that element.
Over a field of characteristic zero these sums have a nonzero
common kernel exactly when $G$ is solvable and its order divides $n$.
The proof passes the equations to quotients by selecting a set of
prefixes and uses local fusion graphs to exclude nonabelian simple
groups. We deduce that the bound $d|G|$ for the nilpotence index
of an algebra whose fixed subalgebra has zero $d$th power is attained
in characteristic zero exactly for solvable groups, provided $d|G|>1$.
The same criterion detects equality in a spectral bound for interval
Cayley graphs. For periodic matrix product states of bond dimension
$b$, a nonzero equation of degree at most $b+1$ occurs at $(b+1)!$
sites exactly for $1\le b\le3$.
In characteristic $p>0$ we bound the lengths by a dimension
inequality for nested group actions. For solvable groups the
admissible lengths are the positive sums $a|G|+bp$ with
$a,b$ nonnegative integers.
\end{abstract}
\maketitle

\section{Introduction}

Let $G$ be a finite group of order $N$. Put $m=n-1$ for $n\ge1$.
For $0\le i\le m$ denote by $p_i(g)$ the word in $G^m$ with
$g$ in the first $i$ positions and $1$ elsewhere. Define $\PP_n(G)$
to be the space of rational-valued functions on $G^m$ satisfying
\begin{equation}\label{eq:prefix}
             \sum_{i=0}^{n-1} f(xp_i(g))=0
        \qquad (x\in G^{n-1},\ g\in G\setminus\{1\}).
\end{equation}
The empty prefix contributes $f(x)$. Multiplication of words is
coordinatewise. The dimension of this kernel is unchanged by
extending scalars to any field of characteristic zero.

\begin{theorem}\label{th:main}
For every finite group and every positive integer $n$,
\[
       \PP_n(G)\ne0\quad\Longleftrightarrow\quad
          G\text{ is solvable and } |G|\mid n .
\]
\end{theorem}

At prime order $p$, a product of $p-1$ copies of a faithful
character gives a solution over $\CC$ for $n=p$. One can also use
$p\oo_{\{x_1\cdots x_{p-1}=1\}}-1$. In \eqn{prefix}
the multiplier is fixed while the prefix varies. At the special
lengths $n=dN$, Section~\ref{sec:intervals} identifies the same
kernel by fixing $d$ consecutive intervals and summing over their
multipliers independently. This is the connection with fixed rings
and graphs.

\subsection*{Fixed rings}
For a group acting by automorphisms of an associative ring $R$,
write $\Tr_G(x)=\sum_{g\in G}g(x)$. We allow rings and algebras
without a unit. The statement $\Tr_G(R)^d=0$ means that every
product of $d$ traces vanishes.

\newpage
\begin{theorem}\label{th:rings}
Suppose the additive group of $R$ is torsion-free and
$\Tr_G(R)^d=0$ for some $d\ge1$. Then
\[
             R^{dN}=0,\qquad
             R^{dN-1}=0\quad\text{if }G\text{ is nonsolvable}.
\]
For $dN>1$, over each field of characteristic zero there exists
a finite-dimensional $G$-algebra $A$ with
\[
                     (A^G)^d=0,\qquad A^{dN-1}\ne0
\]
if and only if $G$ is solvable.
\end{theorem}

Bergman and Isaacs \cite{BI} proved nilpotence assuming only the
absence of additive $N$-torsion. For solvable groups the bound $N$
in the trace-zero case was known. Section~2 of \cite{BG} relates
this problem to consecutive blocks in a free algebra and to the
least eigenvalue of a Cayley graph. A preprint of Grzeszczuk
\cite{Gr} on the trace-zero problem was withdrawn. We do not
use its conclusions. The companion manuscript \cite{actions}
proves the $dN$ bound with the weaker torsion hypothesis and
constructs equality examples for each solvable group.
The question addressed here is which groups can attain the
bound. We give a self-contained proof of Theorem~\ref{th:rings}
from Theorem~\ref{th:main} and coordinate averaging.

\subsection*{Graphs and polynomial identities}
Let $B_m(G)$ be the adjacency matrix on $G^m$ for multiplication
of any nonempty interval on the right by any nonidentity element.
Coordinatewise inversion gives the left convention of \cite{BG}.
The positions changed by a move recover the interval, and a
changed entry recovers the multiplier. In Section~\ref{sec:graph}
we prove, for $n=qN+a$ and $0\le a<N$,
\begin{equation}\label{eq:floor}
        \lambda_{\min}(B_{n-1}(G))
          \ \ge\ -\frac{n(N-1)}2 + \frac{a(N-a)}2 .
\end{equation}
Every solvable group attains this bound for every $n$.
At any positive multiple of $N$, equality characterizes solvability.

Our final application concerns periodic matrix product states with
independent local matrices. They form a class of tensor network
parametrizations \cite{BDG,CLVW}. Let $e(b)$ be the smallest number
of sites admitting a nonzero polynomial equation of total degree
at most $b+1$ at bond dimension $b$, allowing arbitrary finite local
dimensions and working in characteristic zero. Section~\ref{sec:equations}
proves
\begin{equation}\label{eq:factorial}
             e(b)=(b+1)!\quad\Longleftrightarrow\quad
             1\le b\le3 \qquad(b\ge1).
\end{equation}
The companion manuscript \cite{subrank} reduced degree-$(b+1)$ equations
to a slice problem on $\Sym_{b+1}$, proved $e(b)\ge(b+1)!$, and left open
whether equality holds even for $b=4$. Four involutions on five
letters suffice for the strict inequality in every larger width.

\subsection*{Proof outline}
Theorem~\ref{th:main} has two essential steps. First, a solution
on $G$ yields a solution on $G/H$ for every normal subgroup $H$.
Among the $n$ prefixes we retain exactly $n/|H|$. Their locations
are determined by simultaneous eigenspaces of the prefix averages
over $H$. Second, a family of subspaces transported by the prefix
sums for involutions must be constant under suitable connectivity
and generation hypotheses. We prove this by induction on the word
length. The induction passes from a statement about sums of products
of operators to invariance under the individual factors.

The group-theoretic inputs are the odd-order theorem of Feit and
Thompson \cite{FT} and the connectivity theorem of Ballantyne and
Rowley \cite{BR}. The argument using five letters is independent of
both inputs.

Section~\ref{sec:field} treats \eqn{prefix} in positive
characteristic. For any normal subgroup it gives a restriction
on the lengths in terms of the quotient. This restriction is
exact whenever the normal subgroup is solvable. Its proof also
gives the factorial lower bound over fields of characteristic
greater than $b+1$, including finite fields.

\section{Restriction, descent and extension}\label{sec:descent}

Call $n$ admissible for $G$ if $\PP_n(G)\ne0$. Left translation
of the argument of $f$ by a fixed word commutes with all the
operators in \eqn{prefix}. Hence we may always suppose $f(1)\ne0$.

\begin{proposition}\label{prop:operations}
Let $H\le G$.
\begin{enumerate}
\item If $n$ is admissible for $G$, it is admissible for $H$.
\item If $H$ is normal and $n$ is admissible for $G$, then
$|H|\mid n$ and $n/|H|$ is admissible for $G/H$.
\item If $H$ is normal, $s$ is admissible for $H$ and $r$ for
$G/H$, then $sr$ is admissible for $G$.
\end{enumerate}
\end{proposition}

The first assertion follows by restricting a normalized solution
to $H^{n-1}$. We give the other two proofs separately.

\subsection{Descent}
Write $U_i(g)f(x)=f(xp_i(g))$. Let $H$ be normal, let $h=|H|$,
and put
\[
       A_i=\frac{1}{h}\sum_{z\in H}U_i(z),\qquad
       D_i(g)=U_i(g)A_i .
\]
Each $A_i$ projects onto the space fixed by the first $i$ positions
acting simultaneously by $H$.

\begin{lemma}\label{lem:nested}
For all $i,j$ and $g\in G$, $A_jD_i(g)=D_i(g)A_j$.
\end{lemma}
\begin{proof}
For $j\le i$, conjugation by $p_i(g)$ preserves $p_j(H)$ by
normality. The same holds for $p_i(z)$ with $z\in H$.
For $i\le j$, write $p_j(z)=p_i(z)w(z)$, where $w(z)$ is
supported in positions $i+1,\ldots,j$. Translation by $w(z)$
commutes with $D_i(g)$. Moreover
\[
       U_i(z)D_i(g)=D_i(g)=D_i(g)U_i(z)\qquad(z\in H)
\]
since the coset $gH$ is stable under left and right multiplication
by $H$. Averaging over $z$ proves the claim.
\end{proof}

Take a nonzero solution $f$. Averaging \eqn{prefix} over cosets,
using that the sum at $g=1$ is $nf$, gives
\begin{equation}\label{eq:coset}
  \sum_i A_i f=\frac{n}{h}f,\qquad
  \sum_i D_i(g)f=0 \quad(g\notin H).
\end{equation}
By Lemma~\ref{lem:nested} the $A_i$ commute and each preserves
both equations. Choose a nonzero simultaneous component $v$ of $f$.
In particular $v$ satisfies \eqn{coset}, even though the separate
equations \eqn{prefix} need not be preserved in taking components.

Let $J$ consist of the indices with $A_i v=v$. Since $A_0=1$,
the first equation in \eqn{coset} gives
\[
   J=\{0=i_0<i_1<\cdots<i_{q-1}\},\qquad q=n/h.
\]
The second now says $\sum_{j=0}^{q-1}U_{i_j}(g)v=0$ for
$g\notin H$. Choose $x$ with $v(x)\ne0$. Given a word $y\in G^{q-1}$,
let $w(y)$ equal $y_j$ in positions $i_{j-1}+1,\ldots,i_j$
for $1\le j<q$, and $1$ after $i_{q-1}$. Define
\[
                    F(\bar y)=v(xw(y)),\qquad
                    \bar y\in(G/H)^{q-1}.
\]
This is well defined. On block $j$, right translation by an element
$z$ of $H$ is the product of translations by
$p_{i_{j-1}}(z^{-1})$ and $p_{i_j}(z)$, both fixing $v$.
Moreover $w(yp_j(g))=w(y)p_{i_j}(g)$, where the two prefix words
have the appropriate lengths. It follows that $F$ satisfies
\eqn{prefix} on $G/H$, and $F(1)=v(x)\ne0$. This proves descent,
including the case $q=1$. Taking $H=G$ gives $N\mid n$.

\subsection{Extension}
Assume the hypotheses of Proposition~\ref{prop:operations}(3).
Choose solutions $u$ on $H^{s-1}$ and $v$ on $(G/H)^{r-1}$ nonzero
at the identity. Choose a section $\sigma:G/H\to G$ taking $1$ to
$1$. Set $\rho(x)=\sigma(\bar x)^{-1}x\in H$, so that
$\rho(xz)=\rho(x)z$ for $z\in H$.

In a word of length $sr-1$ use the $s-1$ positions $r,2r,\ldots,
(s-1)r$ as separators. Define
\begin{equation}\label{eq:extension}
 f(x)= u\bigl((\rho(x_{jr}))_{1\le j<s}\bigr)
       \prod_{j=0}^{s-1} v\bigl((\bar x_{jr+l})_{1\le l<r}\bigr).
\end{equation}
It is nonzero at the identity. For $g\in H\setminus\{1\}$ the
internal factors are unchanged, and each prefix sum term for $u$
appears $r$ times. For $g\notin H$ group the prefix lengths as
$jr+l$, $0\le l<r$. Only the internal factor of block $j$ changes
as $l$ varies, and its sum is zero. This proves the proposition.

A cyclic group of prime order $p$ has admissible length $p$ by
the example following Theorem~\ref{th:main}. The trivial group
has every positive length. By a composition series and
\eqn{extension}, a solvable group has admissible length $N$.
Taking $H=G$ in the extension step proves admissibility at every
positive multiple of $N$.

\section{A rigidity theorem for involutions}\label{sec:rigidity}

Let $C$ be a nonempty set of involutions in a finite group $L$.
Join two distinct members $s,r$ when $sr$ has odd order. For a
conjugacy class this is the local fusion graph of \cite{BR}.
In this section suppose that
\begin{equation}\label{eq:conditions}
      \text{the graph on $C$ is connected},\qquad
      L=\langle ab:a,b\in C\rangle .
\end{equation}
We do not require $C$ to be a whole conjugacy class. All its
members are conjugate in $L$. Indeed if $(sr)^{2j+1}=1$, then
$r(sr)^j=(sr)^j s$.

Let $V$ be a finite-dimensional vector space over $\QQ$ and
$R_i:L\to\operatorname{GL}(V)$, $1\le i\le m$, representations whose
images commute at distinct positions. On $V$ put
\begin{equation}\label{eq:T}
     T(g)=1+\sum_{i=1}^m R_1(g)\cdots R_i(g).
\end{equation}
At $m=0$ this is the identity.

\begin{theorem}\label{th:rigid}
Under \eqn{conditions} the following hold for every $m$.
\begin{enumerate}
\item Any subspace stable under all $T(a)$, $a\in C$, is stable
under every $R_i(g)$, $g\in L$.
\item If subspaces $V_g\subseteq V$, $g\in L$, satisfy
\begin{equation}\label{eq:transport}
                   T(a)V_g\subseteq V_{ag}
               \qquad (a\in C,\ g\in L),
\end{equation}
then all the $V_g$ are equal.
\end{enumerate}
In particular $\bigcap_{a\in C}\ker T(a)=0$.
\end{theorem}

\subsection{Projecting along the edges}
For $a\in C$ put
\[
        P_a=\prod_{i=1}^m \frac{1+R_i(a)}2,\qquad
        F_a=\operatorname{im} P_a.
\]
Thus $F_a$ is fixed by $a$ at each position separately.

\begin{lemma}\label{lem:project}
For a family as in \eqn{transport} one has
$P_a V_g\subseteq V_g\cap V_{ag}$.
\end{lemma}
\begin{proof}
On a simultaneous eigenspace for the commuting involutions
$R_i(a)$, the eigenvalue of $T(a)$ is a sum of $m+1$ signs
starting with $+1$. Its absolute value is $m+1$ exactly when all
partial products of the signs are positive, that is, on $F_a$.
All other absolute values are integers at most $m$. Consequently
\begin{equation}\label{eq:filter}
       P_a=\prod_{j=0}^{m}
          \frac{T(a)^2-j^2}{(m+1)^2-j^2}.
\end{equation}
By \eqn{transport}, $T(a)^2$ preserves $V_g$, so $P_a$ does also.
Since $T(a)P_a=(m+1)P_a$, the image is in $V_{ag}$ as well.
\end{proof}

\begin{lemma}\label{lem:edge}
If $s,r$ are adjacent, $P_s$ is injective on $F_r$ and
$P_rP_s$ is injective on $F_r$.
\end{lemma}
\begin{proof}
At position $i$, if $R_i(r)v=v$ and $R_i(s)v=-v$ then
$R_i(sr)v=-v$. The odd order of $sr$ implies $v=0$.
Thus the $i$th factor of $P_s$ is injective on vectors fixed by
$R_i(r)$. It preserves the fixed spaces at all other positions,
so the factors can be applied in succession. Now interchange
$r$ and $s$.
\end{proof}

\begin{lemma}\label{lem:paths}
For every $a,t\in C$ and every $g\in L$,
\[
                       V_g\cap F_t\ \subseteq\ V_{ag}.
\]
\end{lemma}
\begin{proof}
For fixed $a$, the inclusion holds at $t=a$ by
Lemma~\ref{lem:project}. Suppose it holds at $s$ and $r$ is
adjacent to $s$. Let $Y=V_g\cap F_r$. Then $P_sY$ is contained
in $V_g\cap F_s$, hence in $V_{ag}$. Applying $P_r$ gives
\[
                       P_r P_s Y\subseteq Y\cap V_{ag}.
\]
By Lemma~\ref{lem:edge} the left side has dimension $\dim Y$.
This proves the inclusion at $r$. Follow a path from $a$ to $t$.
\end{proof}

\subsection{From prefixes to individual positions}
We prove both assertions of Theorem~\ref{th:rigid} simultaneously.
At any fixed length we first deduce (2) from (1). Put
\[
                W=\sum_{g\in L}V_g,\qquad J=\bigcap_{g\in L}V_g .
\]
Both spaces are stable under $T(a)$ for all $a\in C$, by
\eqn{transport}. Thus (1) gives stability under all $R_i(g)$.
Fix $t\in C$. Lemma~\ref{lem:paths} allows a vector in $V_g\cap F_t$
to remain in $F_t$ as the label changes from $g$ to $ag$. Since
$C$ generates $L$, such a vector lies in $J$. Applying $P_t$
to each term of a sum in $W$ gives
\begin{equation}\label{eq:firstfix}
                      W\cap F_t=P_tW\subseteq J.
\end{equation}

We remove one fixed position at a time. Suppose every vector in
$W$ fixed by $R_j(t)$ for $1\le j\le i$ lies in $J$. Take $v\in W$
fixed at the first $i-1$ positions. For $a\in C$ choose $u\in L$
with $tu=ua$. The vector $R_i(u)(1+R_i(a))v$ belongs to $W$
and is fixed at the first $i$ positions. It therefore lies in $J$.
Applying $R_i(u^{-1})$ gives
$R_i(a)v\equiv-v\pmod J$ for every $a\in C$. Hence
$R_i(ab)v\equiv v\pmod J$ for $a,b\in C$. By \eqn{conditions}
this holds for every element of $L$, in particular $t$. Thus
$2v\in J$ and $v\in J$. Starting at \eqn{firstfix} yields $W=J$,
which proves (2).

Assertion (1) is vacuous at length zero. Assume (2) for length
$m-1$ and let $W$ be stable under the prefix sums at length $m$.
Let $T'$ be the prefix sum formed from $R_2,\ldots,R_m$. The identity
\[
                       T(a)=1+R_1(a)T'(a)
\]
shows that $R_1(a)T'(a)$ preserves $W$. Define $W_g=R_1(g)^{-1}W$. Since $T'(a)$ commutes with $R_1(g)$,
\[
       T'(a)W_g\subseteq R_1(g)^{-1}R_1(a)^{-1}W=W_{ag}.
\]
By (2) for the shorter list all $W_g$ coincide with $W_1=W$.
Consequently $W$ is stable under $R_1(g)$ and under all $T'(a)$.
By (1) for the shorter list it is stable under the remaining
individual actions. This closes the induction.

Finally, given a vector $v$ killed by all the $T(a)$, take
$V_1=\QQ v$ and $V_g=0$ for $g\ne1$. Condition \eqn{transport}
holds. By (2) we get $v=0$, proving the theorem.

\section{The obstruction in a simple group}\label{sec:simple}

We record the inputs from finite group theory. Feit and Thompson
\cite{FT} prove that every finite group of odd order is solvable.
Ballantyne and Rowley \cite[Theorem~1]{BR} prove that if $L$ is
finite simple and $C$ is a conjugacy class of involutions in $L$,
the local fusion graph on $C$ is connected.

\begin{proof}[Proof of Theorem~\ref{th:main}]
The positive direction and divisibility were proved in
Section~\ref{sec:descent}. Choose a nonsolvable group with an
admissible length, of smallest possible order. A proper nontrivial
normal subgroup and its quotient would both have admissible lengths
by Proposition~\ref{prop:operations}. They would be solvable, hence
so would the group. Thus our group $L$ is nonabelian simple.

By the odd-order theorem and Cauchy's theorem $L$ has an involution.
Let $C$ be its conjugacy class. The local fusion graph is connected.
The subgroup generated by products $ab$ with $a,b\in C$ is normal.
Since $L$ has trivial center, $C$ contains two different elements,
so this subgroup is nontrivial and is $L$.

On the functions on $L^{n-1}$, let $R_i(g)$ translate position
$i$ on the right by $g$. These representations commute at distinct
positions. Now $T(g)$ is the operator on the left of \eqn{prefix}.
Theorem~\ref{th:rigid} gives a contradiction.
\end{proof}

\subsection{An independent test on five letters}
The following proof of the permutation-group case avoids both
external inputs. Use
\[
\begin{array}{ll}
 a=(0\,1)(2\,3), & b=(0\,2)(1\,3),\\
 c=(0\,3)(1\,2), & t=(0\,1)(2\,4).
\end{array}
\]
They satisfy $ab=c$, and $at,bt,ct$ have orders $3,5,5$,
respectively. Thus the graph on $C=\{a,b,c,t\}$ is connected.
The subgroup generated by the pairs contains $c=ab$, hence every
$x\in C$ since $x=(xc)c$. Theorem~\ref{th:rigid} applies to
$L=\langle C\rangle$. Consequently $L$ has no admissible length.

It follows by restriction and descent that any group having
$\Alt_5$ as a quotient of a subgroup has no admissible length.
This includes $\Sym_r$ and $\Alt_r$ for $r\ge5$. For $r\le4$ both
are solvable.

\section{From prefixes to consecutive intervals}\label{sec:intervals}

For $x\in G^m$ write $x[i,j;g]$ for the word obtained by multiplying
positions $i+1,\ldots,j$ on the right by $g$. Put
\[
                    L_{ij} f(x)=\sum_{g\in G} f(x[i,j;g]).
\]
For $d\ge1$ let $\HH_{m,d}(G)$ consist of the rational-valued
functions on $G^m$ satisfying
\begin{equation}\label{eq:many}
        L_{i_0i_1}\cdots L_{i_{d-1}i_d} f=0
           \qquad(0\le i_0<i_1<\cdots<i_d\le m).
\end{equation}
There are no gaps between the $d$ nonempty intervals. The two
outside pieces are unrestricted. The summation variables for
the $d$ intervals are independent.

\begin{theorem}\label{th:interval}
With $n=m+1$ we have
\[
 \begin{array}{ll}
    \HH_{m,d}(G)=0 &\text{if } n>dN,\\
    \HH_{m,d}(G)=\PP_n(G) &\text{if } n=dN.
 \end{array}
\]
In particular, $\HH_{dN-1,d}(G)\ne0$ exactly for solvable groups.
\end{theorem}

\subsection{A change of coordinates}
Close a word by $x_0=x_n=1$ and set
\[
 z_i=x_{i+1}x_i^{-1},\qquad
 \Omega_n(G)=\{z\in G^n:z_{n-1}\cdots z_0=1\}.
\]
This identifies $G^m$ with $\Omega_n(G)$. Denote by $F$ the
function on $G^n$ equal to $f$ on this slice and zero elsewhere.
Let $D_i$ denote averaging in coordinate $i$ and set $S=\sum_i D_i$.
These $D_i$ are commuting orthogonal projections for the counting
inner product. Each coordinate line meets the slice exactly once.
Hence
\begin{equation}\label{eq:mean}
      \langle F,SF\rangle=\frac nN\|F\|^2,\qquad
      \|F\|^2=\|f\|^2 .
\end{equation}

\begin{lemma}\label{lem:off}
For every $n$, we have $f\in\PP_n(G)$ if and only if
$SF=(n/N)F$.
\end{lemma}
\begin{proof}
On the slice this equality always holds. For a point off the
slice let the product of its increments be $g\ne1$. Recover the
vertices with initial point $g^{-1}$ and terminal point $1$.
Write $x$ for the internal vertices. Changing only increment
$i$ to reach the slice gives the vertices of $xp_i(g)$. Indeed,
changing the initial vertex to $1$ and multiplying the first
$i$ internal vertices by $g$ preserves all other increments.
Thus at this point $NSF$ is the left side of \eqn{prefix}.
Every $x$ and $g\ne1$ occur.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:interval}]
Fix $d+1$ missing increments, with indices $i_0<\cdots<i_d$.
A completion on the slice exists since the last missing increment
can correct the product. Compare two completions with vertices
$x,x'$. The ratios $x_j^{-1}x'_j$ are constant along every
unchanged edge. They are $1$ on the two outside pieces and may
take arbitrary independent values on the $d$ internal intervals.
It follows that $N^{d+1}D_{i_0}\cdots D_{i_d}F$, evaluated at any
point with these prescribed outside increments, equals
$(L_{i_0i_1}\cdots L_{i_{d-1}i_d}f)(x)$ for any one completion
with internal word $x$. In particular
\begin{equation}\label{eq:limited}
 f\in\HH_{m,d}(G)\quad\Longleftrightarrow\quad
 D_{i_0}\cdots D_{i_d}F=0
       \quad\text{for every set of }d+1\text{ indices}.
\end{equation}

Decompose $F$ into simultaneous eigenspaces of the $D_i$.
On each, $S$ counts the projections acting as the identity.
Condition \eqn{limited} means that only counts at most $d$ occur.
For $F\ne0$ their mean, weighted by squared norms, is $n/N$
by \eqn{mean}. This proves vanishing when $n>dN$.
When $n=dN$ the upper limit on the counts is equivalent to
$SF=dF$. Apply Lemma~\ref{lem:off} and Theorem~\ref{th:main}.
\end{proof}

All systems in this section are rational. Their ranks are the
same over every field of characteristic zero. The proof does not
use an order on an arbitrary coefficient field.

\section{Actions on associative rings}\label{sec:actions}

We give the reduction in both directions, since the distinction
between a fixed field and all characteristic-zero fields matters
for sharpness. A $G$-algebra over a field $K$ is an associative
$K$-algebra with an action by $K$-algebra automorphisms.

\subsection{Testing a nonzero product}
Let $a_1\cdots a_m\ne0$ in $R$, with $m>0$. Suppose that the
additive group of $R$ is torsion-free. It embeds in
$\QQ\otimes_{\ZZ}R$, so there is an additive map $\phi:R\to\QQ$
nonzero on this product. Consider
\begin{equation}\label{eq:word}
          f(x)=\phi\big(x_1^{-1}(a_1)\cdots x_m^{-1}(a_m)\big).
\end{equation}
If $\Tr_G(R)^d=0$, this $f$ satisfies \eqn{many}. Indeed, summing
on one interval replaces its product by the trace of that product.
The $d$ consecutive traces multiply to zero, and empty outside
pieces cause no difficulty. Also $f(1)\ne0$.

\subsection{Realizing a solution}
Suppose that $K$ is any field with $N$ invertible. Given a nonzero
$K$-valued solution $f$ of \eqn{many} at $m>0$, let $T$ be the free
nonunital associative $K$-algebra with letters $X_h$ for $h\in G$,
with action $g(X_h)=X_{hg^{-1}}$. Let $I$ be the two-sided ideal
generated by products of $d$ invariant elements. Set
\[
                       A=T/(I+T^{m+1}).
\]
This is a finite-dimensional $G$-algebra. Every invariant in $A$
lifts to an invariant in $T$ by averaging a lift, so $(A^G)^d=0$.
In each positive degree the invariants of $T$ are spanned by orbit
sums of nonempty words. Extend the coefficients
$f(h_1,\ldots,h_m)$ to a functional on $T$ by evaluating them on
$X_{h_1}\cdots X_{h_m}$ and assigning zero to all other degrees.
By \eqn{many} it vanishes on $I$, and it also vanishes on $T^{m+1}$.
Thus $A^m\ne0$.

\begin{proof}[Proof of Theorem~\ref{th:rings}]
Apply \eqn{word} and Theorem~\ref{th:interval} at $m=dN$ and
then, when $G$ is nonsolvable, at $m=dN-1$. For algebras over a
field of characteristic zero we have $\Tr_G(A)=A^G$.

Conversely, for solvable $G$ take a nonzero rational solution at
$m=dN-1>0$. Its image under scalar extension to $K$ gives the
desired algebra by the preceding construction. In fact, clearing
denominators and dividing the integral coefficients by their
greatest common divisor gives an integral solution that stays
nonzero over every field. Thus the solvable examples work whenever
$N$ is invertible.
\end{proof}

\subsection{Generic trace identities}
Let $\mathcal W_m$ be the rational space with basis the words of
length $m$ on the regular $G$-set. Let $\mathcal T_{m,d}$ be spanned
by all expressions
\[
               p\,\Tr_G(w_1)\cdots\Tr_G(w_d)\,v,
\]
where the $w_i$ are nonempty words, $p$ and $v$ may be empty, and
the total length is $m$. The dual of
$\mathcal W_m/\mathcal T_{m,d}$ is precisely $\HH_{m,d}(G)$.
Consequently $\mathcal T_{m,d}=\mathcal W_m$ for $m\ge dN$,
and for $m=dN-1$ this equality holds exactly for nonsolvable $G$.
Position labels can be added without changing the calculation,
by splitting into the direct sum for the different lists of labels.
For $d=1$ this is the trace-space problem of \cite[Section~2]{BG}.

There is also a distinction between fixing $G,d$ and seeking a
statement uniform in the characteristic. For fixed nonsolvable $G$
and $m=dN-1$, the matrix of \eqn{many} is integral and has full
column rank over $\QQ$. Choose a nonzero maximal minor $\delta$.
The same matrix has full column rank over every field of
characteristic not dividing $\delta$. Thus the strict bound holds
over all but finitely many prime characteristics for these $G,d$.

\begin{proposition}\label{prop:prime}
Suppose $G$ acts on a ring $R$ with no additive $N$-torsion.
If $\Tr_G(R)^d=0$ and $R^m\ne0$ for some positive $d,m$, then
there is a finite-dimensional $\mathbb F_p$-algebra witnessing
the same failure, for some prime $p\nmid N$.
\end{proposition}
\begin{proof}
Use the product in \eqn{word} before applying $\phi$. Its
values give a nonzero solution in the additive group of $R$.
Localize that group at powers of $N$. The map is injective by
hypothesis. The values span a nonzero finitely generated module
over $\ZZ[1/N]$. Take a simple quotient of this module. Every
maximal ideal of $\ZZ[1/N]$ is generated by a prime $p\nmid N$.
Thus the quotient yields a nonzero solution over $\mathbb F_p$.
Now use the finite-dimensional construction above.
\end{proof}

\section{The least eigenvalue of the interval graph}\label{sec:graph}

We prove the bound \eqn{floor} and both equality assertions from
the introduction. Let $B=B_m(G)$. We use real coefficients and
the inner product of Section~\ref{sec:intervals}. For $i<j$,
restricting $D_iD_jF$ to the slice gives $N^{-2}L_{ij}f$.
The identity multiplier occurs once per interval, so
\[
            \sum_{i<j}L_{ij}=B+\binom n2 I.
\]
Since $D_i^2=D_i$, it follows from \eqn{mean} that
\begin{align}
 N^2 \langle F,(S-q)(S-q-1)F\rangle
   ={}& 2\langle f,B f\rangle \notag\\
      &+\bigl(n(n-1)-2qnN+q(q+1)N^2\bigr)\|f\|^2 .
      \label{eq:rayleigh}
\end{align}
The left side is nonnegative because the spectrum of $S$ is
integral. Substitution of $n=qN+a$ gives \eqn{floor}.

If $a=0$, equality for a nonzero $f$ means that only counts
$q,q+1$ occur in $F$. The mean is $q$, so this is equivalent to
$SF=qF$. Lemma~\ref{lem:off} and rationality of the equations show
that equality holds exactly when $\PP_n(G)\ne0$. Apply
Theorem~\ref{th:main}. In particular, at $m=N-1$ one obtains
\[
       \lambda_{\min}(B_{N-1}(G))=-\binom N2
           \quad\Longleftrightarrow\quad G\text{ is solvable}.
\]

For a solvable group choose $u\in\HH_{N-1,1}(G)$ nonzero at
the identity. Split the $n$ increment positions into $q$ full
blocks of size $N$ and a last block of size $a$ if $a>0$.
On the internal vertices of each full block take a copy of $u$.
On the last, shorter block take $u$ with trailing arguments set
to $1$. Use the product of these functions, ignoring vertices
between blocks. This defines a nonzero $f$ for which $D_iD_jF=0$
whenever $i,j$ are distinct positions of one block. A contributing
eigenspace has count at most one in each block. In a full block
the mean count is one, since $\langle F,D_iF\rangle=\|F\|^2/N$
for each $i$. Every full block therefore contributes exactly one.
The only possible total counts are $q$ and $q+1$, so the left side
of \eqn{rayleigh} vanishes. This gives equality in \eqn{floor}.

\section{Equations of small degree}\label{sec:equations}

We first isolate a threshold for the product-one slice. Write $\tau(G)$
for the least $n\ge1$ such that some nonzero rational $F$ supported
on $\Omega_n(G)$ satisfies
\begin{equation}\label{eq:product}
      \sum_{z\in G^n} F(z)\prod_{i=0}^{n-1} b_i(z_i)=0
        \qquad\text{whenever }\sum_{g\in G} b_i(g)=0
                 \text{ for every }i .
\end{equation}
For $s\ge1$ put $U(s)=\min\{k\ge1:(s-1)^k<s^{k-1}\}$.

\begin{proposition}\label{prop:threshold}
We have $N\le\tau(G)\le U(N)$. Moreover
\[
       \tau(G)=N\quad\Longleftrightarrow\quad G\text{ is solvable}.
\]
\end{proposition}
\begin{proof}
The product tests span a space of dimension $(N-1)^n$, and the
slice has size $N^{n-1}$. This proves the upper bound. The tests
span the tensor product of the zero-sum spaces, which is the
zero eigenspace of $S$ in Section~\ref{sec:intervals}.
Thus all counts in a nonzero $F$ satisfying \eqn{product} are
at least one. Their mean is $n/N$. This gives $n\ge N$, and at
$n=N$ the condition is exactly $SF=F$. Apply Lemma~\ref{lem:off}
and Theorem~\ref{th:main}.
\end{proof}

\begin{lemma}\label{lem:normal}
For every normal subgroup $H$ one has $\tau(G)\le\tau(H)\tau(G/H)$.
\end{lemma}
\begin{proof}
Let $\pi:G\to G/H$. Take solutions $u,v$ of \eqn{product} of
lengths $s,r$ for $H,G/H$. Each can be taken nonzero at the
identity. In fact a point of the slice has the form
$(x_{i+1}x_i^{-1})_i$ with $x_0=x_n=1$, and the coordinate
changes $z_i\mapsto x_{i+1}z_ix_i^{-1}$ preserve the product and
the test space.

Divide $sr$ positions into $s$ successive blocks of length $r$.
For a block $z^{(i)}$ write $y_i$ for its product, with later
entries on the left. Use
\[
                  u(y_1,\ldots,y_s)\prod_i v(\pi z^{(i)})
\]
if all $y_i\in H$, and zero otherwise. This function is supported
on the slice and nonzero at the identity. In testing it, fix the
product $y\in H$ of block $i$. Its contribution is
\[
           B_i(y)=\sum_{z_{r-1}\cdots z_0=y}
                          v(\pi z)\prod_j b_{ij}(z_j).
\]
Summing over $y\in H$ admits every word in the support of
$v(\pi z)$. On grouping by cosets, each local test becomes its
sum over fibers of $\pi$ and still has zero sum. Thus
$\sum_{y\in H}B_i(y)=0$ by the property of $v$. Apply the property
of $u$ to the $B_i$.
\end{proof}

\subsection{Periodic matrix product states}
Fix a field $K$ of characteristic zero and a positive integer $b$.
For arbitrary nonempty finite sets $I_1,\ldots,I_n$, consider
the arrays
\begin{equation}\label{eq:model}
 T(w)=\Tr(X_{1,w_1}\cdots X_{n,w_n}),\qquad
           w\in I_1\times\cdots\times I_n ,
\end{equation}
where the $X_{i,j}$ vary independently over $b$ by $b$ matrices.
A polynomial equation is a polynomial in the entries of $T$ that
vanishes throughout this parametrization, equivalently on its
Zariski closure. Let $e(b)$ be the least positive $n$ admitting
such a nonzero polynomial of total degree at most $b+1$ for some
choice of the $I_i$.

\begin{samepage}
\begin{theorem}\label{th:degree}
For $M=(b+1)!$ one has
\[
            e(b)=\tau(\Sym_{b+1}),\qquad
            M\le e(b)\le 2U(M/2).
\]
Equality on the left holds precisely for $b\le3$. In particular
\[
     e(1)=2,\quad e(2)=6,\quad e(3)=24,\quad
     121\le e(4)\le488,\quad 721\le e(5)\le4234.
\]
\end{theorem}
\end{samepage}

The reduction to a permutation group is from \cite{subrank}. We give
the details to specify the quantifier over local dimensions.
Since the parametrization is a cone and $K$ is infinite, every
homogeneous component of a vanishing polynomial vanishes separately.
A nonzero constant cannot vanish.

\subsection{Polarization}
Fix a positive degree $s$. For $\sigma_0=\sigma_n=1$ and
$\sigma_1,\ldots,\sigma_{n-1}\in\Sym_s$ consider
\begin{equation}\label{eq:polar}
       \prod_{j=1}^s
       \Tr\bigl(X_{1,\sigma_1(j)}\cdots X_{n,\sigma_n(j)}\bigr).
\end{equation}
A dependence gives a polynomial equation at $s$ local labels per
site. Indeed the last label identifies each factor, so the
corresponding monomials in the array variables are distinct.

Conversely, suppose a homogeneous polynomial $P$ of degree $s$
vanishes on \eqn{model}. Replace every $X_{i,a}$ by
$\sum_{j=1}^s t_{i,a,j}Y_{i,j}$ with independent scalars $t_{i,a,j}$.
Given any list of local words $w_1,\ldots,w_s$, take the coefficient
of
\[
                         \prod_{i,j} t_{i,w_j(i),j}.
\]
Each $Y_{i,j}$ occurs once. Ordering the factors by their labels at
site $n$ gives a linear relation among \eqn{polar}. The coefficient
of the identity tuple equals the coefficient of $\prod_j T(w_j)$
in $P$ multiplied by the product of the factorials of the
multiplicities of the distinct words. To see this, the identity
tuple assigns the same new label to each position of a factor.
Only factors with identical original words can exchange these
labels. All the factorials are nonzero. Thus independence of
\eqn{polar} implies $P=0$, as asserted.

\subsection{The cuts between sites}
Since the functions \eqn{polar} are multilinear in the individual
matrices, it suffices to test them on matrix units. At the cut from
site $i$ to site $i+1$ the column indices at the first site must
match the row indices at the second in the order prescribed by
$z_i=\sigma_{i+1}\sigma_i^{-1}$. Cut zero goes from site $n$ back to
site $1$. The tuples of cut permutations run bijectively over
$\Omega_n(\Sym_s)$. The tests at one cut have the form
\[
         U_z(u,v)=\oo_{\{u=v\circ z\}},\qquad
          u,v:\{1,\ldots,s\}\to\{1,\ldots,b\}.
\]
Each matrix unit has two independent indices, so the tests may be
prescribed independently at different cuts.

For $s\le b$, taking $v$ injective isolates each permutation.
For $s=b+1$, every $v$ repeats a value. A transposition $\rho$
interchanging equal positions of $v$ pairs the permutations $z$
and $\rho z$. Thus $z\mapsto\sgn(z)U_z(u,v)$ has sum zero.
If $v$ has only one repeated pair and $u=v\circ z$, the test is,
up to sign, $\oo_{\{z\}}-\oo_{\{\rho z\}}$. We can choose any
transposition and any $z$. These differences span the zero-sum
space because the transpositions generate $\Sym_s$. The signs
multiply to one on the slice. Therefore a dependence at degree
$b+1$ is exactly a nonzero solution of \eqn{product}. All coefficient
matrices are rational.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:degree}]
The preceding calculation proves $e(b)=\tau(\Sym_{b+1})$.
Use Proposition~\ref{prop:threshold} for the lower bound and
Lemma~\ref{lem:normal} for the upper bound, with $\Alt_{b+1}$
of index two. The five-letter argument in Section~\ref{sec:simple}
gives the equality classification directly. The numerical bounds
follow from $U(60)=244$ and $U(360)=2117$, by integer comparisons.
\end{proof}

Relabeling the variables in a dependence among \eqn{polar} puts a
nonzero coefficient at the identity tuple. The resulting polynomial
takes this value on the diagonal array equal to one on constant
words and zero elsewhere. The degree bound is essential. Higher
degrees might separate diagonal arrays earlier, so
Theorem~\ref{th:degree} does not determine the stabilization order
of unrestricted border subrank.

\section{Lengths over an arbitrary field}\label{sec:field}

Let $K$ be a field of characteristic $p$, allowing $p=0$.
Write $\Lambda_K(G)$ for the set of positive lengths admitting a
nonzero $K$-valued solution of \eqn{prefix}, together with $0$.
Set $\mathbb N=\{0,1,2,\ldots\}$. All the following identities
between sets of lengths are identities of subsets of $\mathbb N$.
In particular $p\mathbb N=\{0\}$ in characteristic zero.

\begin{theorem}\label{th:sets}
For a normal subgroup $H$ of order $h$,
\begin{equation}\label{eq:sets}
        \Lambda_K(G)\ \subseteq\ h\Lambda_K(G/H)+p\mathbb N,
\end{equation}
with equality if $H$ is solvable. In particular,
\[
 \Lambda_K(G)\subseteq N\mathbb N+p\mathbb N,
 \qquad
 \Lambda_K(G)=N\mathbb N+p\mathbb N\quad\text{if $G$ is solvable}.
\]
If $p$ is positive and divides $N$, then $\Lambda_K(G)=p\mathbb N$.
For $0<n<p$ one has $n\in\Lambda_K(G)$ exactly when $G$ is
solvable and $N\mid n$.
\end{theorem}

The issue in \eqn{sets} is an inequality between integers.
The first equation of \eqn{coset} yields only $hq\equiv n\pmod p$
in positive characteristic. We need a component with $hq\le n$.
We shall obtain one by adding an auxiliary group coordinate.

\subsection{Two elementary operations}
The set $\Lambda_K(G)$ is closed under addition. Given two
positive admissible lengths $a,b$, multiply the corresponding
solutions on positions $1,\ldots,a-1$ and $a+1,\ldots,a+b-1$,
leaving position $a$ unused. In the prefix sum, first sum over
the lengths less than $a$, then over the remaining lengths.
Each sum vanishes by the equation for its own factor.
Also $p\mathbb N\subseteq\Lambda_K(G)$ by constant functions.

If $p>0$ divides $N$, choose an element $g$ of order $p$.
The $U_i(g)$ commute and their $p$th powers are the identity.
Hence $(\sum_i U_i(g))^p=nI$. A nonzero solution forces $p\mid n$.
Thus in proving \eqn{sets} for $n\notin p\mathbb N$ we may assume
that $h$ is invertible in $K$.

\subsection{An inequality for nested actions}
For this subsection $H$ is any finite group of order $h$ invertible
in $K$. Let $V$ be a finite-dimensional $K$-vector space, and
let $R_i:H\to \operatorname{GL}(V)$, $0\le i<n$, satisfy
\begin{equation}\label{eq:nest}
 R_j(g)R_i(a)R_j(g)^{-1}=R_i(gag^{-1})\qquad(i\le j).
\end{equation}
For example, take $R_i$ to be the prefix translations $U_i$
restricted to $H$. On $W=\operatorname{Map}(H,V)$ define
\[
 (B_i(g)w)(x)=R_i(g)w(xg),\qquad E_i=h^{-1}\sum_{g\in H} B_i(g).
\]
The $B_i$ also satisfy \eqn{nest}. Hence $B_j(g)$ commutes with
$E_i$ for $i\le j$, and the $E_i$ are commuting projections.
For $0\le j\le n$ let $\mathcal F_{j,r}$ be the sum of the joint
eigenspaces on which at least $r$ of $E_0,\ldots,E_{j-1}$ act as
the identity. In particular $\mathcal F_{j,0}=W$.
Write $W_U=\operatorname{Map}(H,U)$ for $U\le V$.

\begin{theorem}\label{th:flag}
For every $U\le V$ and every $d\ge0$,
\begin{equation}\label{eq:flag}
            \sum_{r=1}^d\dim(\mathcal F_{j,r}\cap W_U)
                        \ \le\ j\dim U .
\end{equation}
Consequently, if $U\ne0$ and $W_U\subseteq\mathcal F_{j,r}$,
then $hr\le j$.
\end{theorem}
\begin{proof}
Fix $d$ and write $m_j(U)$ for the left side. The assertion is
clear for $j=0$. Suppose it holds at $j$. Choose $U$ maximizing
\[
                     m_{j+1}(U)-(j+1)\dim U
\]
and, among maximizers, having largest dimension. This $U$ is
unique. Indeed for a fixed subspace $F\le W$, the function
$\phi(X)=\dim(F\cap W_X)$ satisfies
\[
         \phi(X)+\phi(Y)\le\phi(X+Y)+\phi(X\cap Y)
\]
by the dimension formula. The objective has the same property,
so the sum and intersection of two maximizers maximize it.

Now $B_j(g)$ preserves every $\mathcal F_{j+1,r}$ and carries
$W_U$ to $W_{R_j(g)U}$. Uniqueness gives $R_j(g)U=U$. In
particular $E_j$ preserves $W_U$. Splitting by this projection,
the part in $\ker E_j$ has unchanged count, while the part in
$\operatorname{im} E_j$ gains one. Summing over $r$ gives
\begin{align*}
 m_{j+1}(U)-m_j(U)
    ={}&\dim(\operatorname{im} E_j\cap W_U)\\
       &-\dim(\mathcal F_{j,d}\cap\operatorname{im} E_j\cap W_U).
\end{align*}
A vector fixed by every $B_j(g)$ is determined by its value
at $1$, since $w(x)=R_j(x^{-1})w(1)$. The right side is thus at
most $\dim U$. By induction the maximum is at most zero, which
proves \eqn{flag} for all subspaces at $j+1$.
For the consequence take $d=r$ and use $\dim W_U=h\dim U$.
\end{proof}

\subsection{Retaining a short set of prefixes}
Let $n\in\Lambda_K(G)\setminus p\mathbb N$. Take
$V=\operatorname{Map}(G^{n-1},K)$, write $R_i(t)=U_i(t)$ for
$t\in G$, and take $U$ to be the nonzero solution space. Use
the preceding construction over $H\triangleleft G$. For $t\in G$
define on $W$
\begin{align}
 (C_i(t)w)(x)
   &=\sum_{y\in H}R_i(x^{-1}ty)w(y)  \notag\\
   &=hR_i(x^{-1}t)(E_iw)(1).\label{eq:combined}
\end{align}
In particular $C_i(1)=hE_i$.

\begin{lemma}
Each $C_i(t)$ commutes with every $E_j$.
\end{lemma}
\begin{proof}
Compare the terms with fixed last argument $z$ in the products
$C_i(t)C_j(1)$ and $C_j(1)C_i(t)$. The required identity is
\[
 R_i(x^{-1}ty)R_j(y^{-1}z)
     =R_j(x^{-1}u)R_i(u^{-1}tz).
\]
For $i\le j$ take $u=xy^{-1}z$, and for $j<i$ take
$u=tzy^{-1}t^{-1}x$. In each case \eqn{nest} proves the identity,
and $y\mapsto u$ permutes $H$ by normality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sets}]
For every $w\in W_U$ we have
\begin{equation}\label{eq:big}
 \sum_i C_i(1)w=nw,\qquad \sum_i C_i(t)w=0\quad(t\notin H).
\end{equation}
Indeed, in the sum over $i$ the terms with $x^{-1}ty\ne1$ vanish
by \eqn{prefix} for $w(y)$. The lemma shows that both equations
hold on each simultaneous component of $w$.

Theorem~\ref{th:flag} gives a vector in $W_U$ outside
$\mathcal F_{n,\lfloor n/h\rfloor+1}$. Choose a nonzero component
$w$ with set of identity projections $J$ of size $q\le n/h$.
By \eqn{big}, $hq=n$ in $K$. Hence $q>0$ and
$n=hq+bp$ for some integer $b\ge0$.
For each $i\in J$, the fixed vector formula gives
\[
 w(x)=R_i(x^{-1})v\quad(x\in H),\qquad v=w(1)\ne0.
\]
By \eqn{combined} and \eqn{big} we get
$\sum_{i\in J}R_i(t)v=0$ for $t\notin H$.

Write $J=\{i_0<\cdots<i_{q-1}\}$. This time $i_0$ may be positive.
Multiplication of the last sum by $R_{i_0}(t)^{-1}$ removes the
first $i_0$ positions from all the prefixes. Moreover for $a\in H$
we have $R_i(a)v=R_{i'}(a)v$ whenever $i,i'\in J$. Thus right
multiplication by $a$ on any block between successive retained
indices fixes $v$. Use the block substitution of
Section~\ref{sec:descent}, leaving the positions up to $i_0$
and after $i_{q-1}$ unchanged. This gives a nonzero solution on
$G/H$ of length $q$, proving \eqn{sets}.

If $H$ is solvable, it has length $h$ over $\QQ$ and hence over
$K$, by passing to a primitive integral solution. Formula
\eqn{extension} is valid over any field. It gives
$h\Lambda_K(G/H)\subseteq\Lambda_K(G)$. Addition of multiples
of $p$ proves equality. Taking $H=G$ gives the assertion about
$N\mathbb N+p\mathbb N$.

Finally, assume $0<n<p$. In \eqn{sets}, descent therefore
forces $hq=n$ in the integers. For $p=2$ we have $n=1$, and the
statement is immediate. Otherwise Theorem~\ref{th:rigid} remains
valid over $K$ for $m+1\le n$. In fact, on a joint eigenspace let
$j$ count the negative partial products in \eqn{T}. Replace
\eqn{filter} by
\[
             P_a=\prod_{j=1}^m
               \frac{T(a)^2-(m+1-2j)^2}{4j(m+1-j)} .
\]
The denominators are nonzero, as is $m+1$, and all other steps
of the proof use only linear algebra and $2\ne0$. The argument
of Section~\ref{sec:simple} now applies, since restriction keeps
the length and descent only decreases it.
\end{proof}

\begin{corollary}\label{cor:section}
Suppose $L\le G$, $H\triangleleft L$ and $L/H$ is nonsolvable.
If $p>0$, $n\in\Lambda_K(G)$ and $p\nmid n$, then $n>p|H|$.
\end{corollary}
\begin{proof}
Restrict to $L$ and write $n=|H|q+bp$ with
$q\in\Lambda_K(L/H)$. Then $p\nmid q$ and $q>p$ by
Theorem~\ref{th:sets}.
\end{proof}

\subsection{Product tests and polynomial equations}
Use $\tau_K(G)$ for the threshold of \eqn{product} over $K$.
Use $e_K(b)$ for the least length for a nonzero equation of
degree at most $b+1$ vanishing on the arrays in \eqn{model}
over $K$, including when $K$ is finite.

\begin{proposition}\label{prop:fielddegree}
If $N$ is invertible in $K$, then
\[
                    N\le\tau_K(G)\le\tau(G).
\]
If $(b+1)!$ is invertible in $K$, then
\[
               (b+1)!\le e_K(b)=\tau_K(\Sym_{b+1})\le e(b).
\]
In particular $e_K(1),e_K(2),e_K(3)$ equal $2,6,24$ respectively
whenever the corresponding factorial is invertible.
\end{proposition}
\begin{proof}
For the first upper bound it suffices to test \eqn{product}
on products of differences of point masses. Their entries are
integers. As before, a primitive solution remains nonzero over $K$.

For the lower bound take $H=G$ and the prefix actions as in the
proof of Theorem~\ref{th:sets}. A function $w$ on the extended
word space is a function of the increments on all of $G^n$.
Use $x_0\in G$ as the extra argument of $w$ and fix $x_n=1$.
Changing $x_0,\ldots,x_i$ simultaneously by right multiplication
changes only increment $i$, and that increment ranges over $G$.
Thus $E_i$ averages coordinate $i$. The orthogonal complement
of the product tests for the coordinatewise sum pairing is the
sum of the spaces of functions independent of at least one
specified coordinate. Indeed the zero-sum subspace at one
coordinate has annihilator the constants, and we take the
tensor product of the quotient maps by these annihilators.
This sum of spaces is precisely $\mathcal F_{n,1}$.

Let $U$ be the space of solutions of \eqn{product} written on
the internal vertices. Viewed as a function of all increments,
a solution is supported at $x_0=1$. Moving its support to
$x_0=t$ with unchanged internal vertices changes only the first
increment, by a permutation. The product tests are preserved.
Taking sums gives $W_U\subseteq\mathcal F_{n,1}$, so
Theorem~\ref{th:flag} gives $N\le n$ whenever $U\ne0$.

Finally, the polarization and cut arguments of
Section~\ref{sec:equations} require
only that the factorials through $(b+1)!$ be units and that
there be more than $b+1$ field elements. The former implies the
latter. In the cone and polarization arguments all scalar
variables have degree at most $b+1$ individually. Repeated
univariate interpolation therefore suffices even over finite
fields. The tests on matrix units give the same spanning
statements over $K$. This proves the second assertion.
\end{proof}

\section{Questions and verification}\label{sec:verify}

For a nonsolvable group, how large is the difference between
$dN$ and the largest possible nilpotence index in characteristic
zero? Does the strict inequality persist over every field in
which $N$ is invertible? On the graph side we have characterized
equality when $N$ divides $n$. For a fixed nonsolvable group it
remains to determine all other $n$ at which \eqn{floor} is sharp.
The first unknown site counts in Theorem~\ref{th:degree} are
$e(4)$ and $e(5)$. In positive characteristic we do not know
whether a nonsolvable group can have a length in
$\Lambda_K(G)\setminus p\mathbb N$.

\subsection*{Formal verification}
The accompanying Lean 4.37.1 sources contain formal proofs of the
reductions, the rigidity argument and the applications. The two
external group theorems in Section~\ref{sec:simple} enter as
explicit hypotheses named \Lean{Star.OddOrderInput} and
\Lean{Star.FusionInput}. Their proofs are not part of this
formalization. The separate proof for the symmetric and alternating
groups and its application to \eqn{factorial} use neither
hypothesis. In the table, omit the common namespace \Lean{Audit}
and abbreviate \Lean{Multiple} and \Lean{Replica.Degree} by
\Lean{M} and \Lean{D}, respectively.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Quotient and extension & \Lean{Descend.divide\_period}, \Lean{M.normal\_product}\\
Rigidity & \Lean{Star.separate\_sites}, \Lean{Star.fusion\_rigid}\\
Solvability criterion & \Lean{M.prefixes\_iff}\\
Five letters & \Lean{Star.Five.witness}, \Lean{Star.no\_period}\\
Consecutive intervals & \Lean{M.prefix\_criterion}, \Lean{M.graph\_algebra}\\
Ring action & \Lean{M.nonsolvable\_ring}, \Lean{M.algebra\_iff}\\
Finite-field reduction & \Lean{IntegralWords.finite\_obstruction}\\
Spectrum & \Lean{Spectrum.spectral\_bound}, \Lean{M.graph\_iff}\\
Product tests & \Lean{M.equality\_iff}\\
Low-degree equations & \Lean{M.polynomial\_by\_five}\\
Nested actions & \Lean{Level.bound}, \Lean{Level.low\_enough}\\
Lengths over fields & \Lean{Modular.quotient\_bound}, \Lean{Modular.formula}\\
Short lengths & \Lean{Modular.below\_char}\\
Product tests over fields & \Lean{Level.product\_lower}, \Lean{Level.field\_threshold}\\
Finite fields & \Lean{D.field\_tests}, \Lean{D.field\_obstruction}\\
\bottomrule
\end{tabular}
\end{center}

The formal construction of a finite algebra uses shift operators
on functions of bounded word length. It realizes the same word
conditions as the quotient in Section~\ref{sec:actions}. The
spectral results are phrased as inequalities for eigenvectors
and existence of eigenvectors at the stated bound. The formal
statements and the mathematical text require a separate comparison.

\subsection*{AI USE DECLARATION}
OpenAI Codex developed the arguments in Sections~\ref{sec:descent}
and~\ref{sec:rigidity}, applied the two cited inputs in
Section~\ref{sec:simple}, and developed or adapted the reductions
and applications in Sections~\ref{sec:intervals}--\ref{sec:equations}
from the companion manuscripts. It developed the dimension
inequality and its applications in Section~\ref{sec:field}.
It drafted and revised all sections,
prepared the bibliography, wrote the Lean sources and produced the
verification scripts. The computations and formal proofs do not
establish priority or constitute independent peer review.

\end{document}